\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,etoolbox}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Quantitative certificates and linear programming for replicator attractors},pdfauthor={Ruixue Yuan and Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\cont}{cont}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Var}{Var}
\newcommand{\one}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathcal P}
\newcommand{\RR}{\mathcal R}
\newcommand{\CC}{\mathcal C}
\newcommand{\DD}{\mathcal D}
\newcommand{\ActA}{\mathsf{A}}
\newcommand{\ActB}{\mathsf{B}}
\newcommand{\ActO}{\mathsf{O}}
\newcommand{\flow}{\widehat\varphi}
\title{Quantitative certificates and linear programming\\ for replicator attractors}
\author{Ruixue Yuan and Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1.35em}
\begin{abstract}
How fast does the probability of play outside a sink equilibrium decay under the replicator dynamics? We sum products of action probabilities raised to positive powers over all outside profiles. The worst local exponent is the largest ergodic mean growth rate of a minimal group of deviations leading outside the sink.

In bimatrix games the exponent is a maximum of linear forms in the powers. Linear programming decides whether contracting powers exist and, if so, computes the supremum of normalized decay rates. For unit powers, nonpositive cavity sums give a uniform~$O(t^{-2})$ bound, sharp with ties. A hierarchy of linear tests in logarithmic coordinates certifies exponential decay with H\"older dependence on the initial error, uniformly under small payoff perturbations. For two players it succeeds whenever contracting powers exist and also in a strict two-by-three game without such powers. For three players a relaxation over joint distributions can give a positive upper bound for a negative exponent.
\end{abstract}
\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\small\setlength{\baselineskip}{12.2pt}
\tableofcontents
\endgroup

\section{Introduction}
An action can be rare for a long time before it begins to affect play. This delay matters when the attracting set is a union of faces. A trajectory may spend most of a long transient near one face and approach the union through another. Even if every nearby trajectory converges exponentially, the time needed to halve the initial error may be unbounded.

We ask which uniform estimates one can certify from a finite payoff table. The first question is whether a suitable choice of powers makes a measure of the error contract over a fixed time interval. The second is whether the error decays exponentially in time if one allows a fractional power of the initial error in the bound. In two-player games the first question has an exact linear programming solution. For the second we give a sequence of finite tests that can also certify games in which every choice of powers fails.

\subsection{The set to be tested}

Player~$i\in\{1,\ldots,N\}$ has a finite nonempty action set~$A_i$. Write~$A=\prod_i A_i$ for the set of pure profiles and~$X=\prod_i\Delta(A_i)$ for the space of mixed profiles. We extend the payoffs~$u_i$ by independent mixing. The replicator flow~$\varphi_t$ on~$X$ is given by
\begin{equation}\label{rd}
 \dot x_{ia}=x_{ia}r_{ia}(x),\qquad
 r_{ia}(x)=u_i(a,x_{-i})-u_i(x)\,.
\end{equation}
Each coordinate retains its sign in both time directions. In particular all faces and their relative interiors are invariant.

The preference graph on~$A$ has an edge for each unilateral change of action that weakly increases the deviating player's payoff. A \emph{sink equilibrium} is a strongly connected component~$H$ with no outgoing edge. We fix one such component and put~$E=A\setminus H$. The \emph{content} of~$H$ and the probability of play outside~$H$ are
\begin{equation*}
 K=\cont(H)=\Big\{x\in X:\prod_i\supp x_i\subseteq H\Big\},\qquad
 Z(x)=\sum_{p\in E}\prod_i x_{i,p_i}\,.
\end{equation*}
Thus~$K=Z^{-1}(0)$ is a union of product faces. All neighborhoods below are relative to~$X$.

A nonempty compact invariant set~$D$ is \emph{attracting} if there is a neighborhood~$V$ of~$D$ such that~$\sup_{x\in V}\dist(\varphi_t x,D)\to0$ as~$t\to\infty$. We allow~$D=X$. An inclusion-minimal attracting set is a \emph{minimal attractor}. This uniform definition agrees with~\cite[Definition~3.2]{BS}, since taking the forward saturation of~$V$ preserves uniform attraction.

\subsection{Results and relation to previous work}

Biggar and Shames~\cite[Theorem~5.2]{BS} proved that~$K$ lies in a single chain component of the replicator flow. Whether it attracts a neighborhood depends on more than the preference graph. In the four-by-four family of~\cite[Theorem~1.1 and Proposition~6.1]{YuanSunThreshold}, the graph stays fixed as two payoffs vary. In the notation of that paper, fixed powers contract exactly for~$a<r$, uniform exponential decay holds exactly for~$a<6r$, and attraction holds exactly for~$a\le6r$. We study how to certify the first two properties in general games.

\paragraph{Growth along the boundary.}
When a single action is rare, the time average of its per capita growth rate describes its ability to invade a face. Such averages play a central role in permanence theory~\cite[Section~2.2]{HS}. At an intersection of faces, several actions may have to occur together to produce an outside profile. We keep track of the relative contributions of all outside monomials as their sum tends to zero. Theorems~\ref{wt:criterion} and~\ref{rate} identify exactly which groups of actions determine the worst local exponent. For rational data, Proposition~\ref{wt:semidecision} gives a search for polynomial certificates.

\paragraph{Tests on the payoff table.}
In bimatrix games, Biggar and Papadimitriou~\cite{BP} test two-by-two subgames with precisely one profile outside~$H$. They call these subgames cavities. Abbadi, Laraki and Mertikopoulos~\cite{ALM} consider aggregate deviations between all pairs of inside and outside profiles for several learning dynamics. For the replicator flow, Theorem~\ref{bimat} reduces the exact weighted exponent to single-player losses and weighted cavity sums. Proposition~\ref{weak} treats the equality case of the unweighted test. Corollary~\ref{opt} and Proposition~\ref{cycle} give an optimization algorithm and short witnesses of infeasibility.

\paragraph{Transient behavior.}
Logarithmic rescaling near the boundary of a polytope leads to piecewise linear models for passage along its edges~\cite{ADP}. We allow several actions of each player to remain active simultaneously and use a differential inclusion to describe the possible velocities. Theorem~\ref{finite} turns a finite obstruction to such motion into an explicit exponential estimate. Section~\ref{sec:examples} separates the tests in strict bimatrix games. Section~\ref{sec:three} shows why the two-player implication from contracting powers to a finite obstruction fails with three players.

\subsection{Minimality}

The following argument extends the face argument for strict bimatrix games in~\cite[Lemma~2.3]{YuanSunThreshold} to any number of players and to ties.

\begin{lemma}\label{minimal}
If~$K$ is attracting, then it is a minimal attractor.
\end{lemma}
\begin{proof}
On the relative interior of any face, fix a reference action~$b_i$ in each player's support. The log ratios~$\log(x_{ia}/x_{ib_i})$ for the other supported actions give Euclidean coordinates. Each velocity~$u_i(a,x_{-i})-u_i(b_i,x_{-i})$ is independent of that player's coordinates. The divergence is zero, so the flow preserves Lebesgue volume in these coordinates.

Let~$D\subseteq K$ be attracting and choose a face~$F$ of least dimension meeting~$D$. The compact set~$D\cap F$ lies in the relative interior of~$F$. On~$F$, uniform approach to~$D$ implies uniform approach to~$D\cap F$ by compactness. If~$\dim F>0$, take a compact neighborhood of~$D\cap F$ in the relative interior of~$F$, contained in the attracting neighborhood. A sufficiently large time map sends it into its interior, leaving out a nonempty open subset. This contradicts volume preservation. Thus~$D$ contains a vertex.

If a sequence of past states~$\varphi_{-t_k}x$ approaches~$D$ with~$t_k\to\infty$, uniform attraction applied for times~$t_k$ gives~$x\in D$. The open edge of a strict improvement has the tail as its backward limit. Hence if its tail lies in~$D$, so does its head by closedness. A tied edge consists of stationary points, so its intersection with~$D$ is both relatively open and closed on the edge. Strong connectivity now gives~$H\subseteq D$.

Induct over faces~$F\subseteq K$ whose relative boundary already lies in~$D$. If~$F\setminus D$ is nonempty, choose a relatively open neighborhood~$O$ of~$D\cap F$ in~$F$ with closure in the attracting neighborhood and missing a closed ball of positive radius in the relative interior of~$F$. For large~$T$, $\varphi_T\overline O\subset O$. Thus~$F\setminus O$ is a compact subset of the relative interior with nonempty interior that~$\varphi_{-T}$ sends into its interior. The same volume contradiction proves~$F\subseteq D$.
\end{proof}

\section{The exact exponent for fixed powers}\label{wt:section}

Assign a weight~$w_{ia}>0$ to each action. For~$p\in E$ let
\begin{equation*}
 m_p(x)=\prod_i x_{i,p_i}^{w_{i,p_i}},\qquad
 Z_w(x)=\sum_{p\in E}m_p(x),\qquad
 f_p(x)=\sum_i w_{i,p_i}r_{i,p_i}(x)\,.
\end{equation*}
We have~$Z_{\one}=Z$ and~$Z_w^{-1}(0)=K$ for every positive~$w$. We ask whether there are~$T,\delta>0$ and~$0<\kappa<1$ such that
\begin{equation*}\tag{W}\label{wt:W}
 Z_w(x)<\delta\quad\Longrightarrow\quad Z_w(\varphi_T x)\le\kappa Z_w(x)\,.
\end{equation*}
If~$E=\varnothing$, this holds trivially and~$K=X$. Throughout the rest of the paper we assume~$E\ne\varnothing$.

\begin{lemma}\label{wt:trapping}
Condition~\eqref{wt:W} is equivalent to the existence of~$M,c,\delta'>0$ such that
\begin{equation*}
 Z_w(\varphi_t x)\le M e^{-ct}Z_w(x)\qquad(t\ge0,\ Z_w(x)<\delta')\,.
\end{equation*}
Either condition makes~$K$ a minimal attractor.
\end{lemma}
\begin{proof}
Support invariance and~\eqref{rd} give, even for weights below one,
\begin{equation}\label{cocycle}
 m_p(\varphi_t x)=m_p(x)\exp\!\left(\int_0^t f_p(\varphi_s x)\,ds\right).
\end{equation}
A zero monomial stays zero, so no differentiation across a face is needed. Set~$B_0=\max_{p\in E,\,x\in X}|f_p(x)|$. For~$t=kT+s$ with~$0\le s<T$, iteration of~\eqref{wt:W} followed by~\eqref{cocycle} gives the bound~$e^{B_0T}\kappa^k Z_w(x)$. Conversely, take~$T$ large enough that~$Me^{-cT}<1$.

For~$0<d<\delta$ put~$D=\{Z_w\le d\}$. Since~$\varphi_TD\subseteq\{Z_w<d\}$, the compact neighborhood~$U=\bigcup_{0\le s\le T}\varphi_s D$ is forward invariant and~$\varphi_TU\subseteq\operatorname{int}_X U$. The estimate on~$D$, uniform over all later times, also gives uniform convergence of~$Z_w$ to zero on~$U$. By compactness this is uniform attraction to~$K$, and invariance gives~$\bigcap_{t\ge0}\varphi_t U=K$. Apply Lemma~\ref{minimal}.
\end{proof}

\subsection{Minimal deviations from a support}

A \emph{rectangle} is a product~$F=\prod_i F_i$ of nonempty action sets~$F_i\subseteq A_i$. Let~$X_F^\circ$ denote the relative interior of its face, where~$\supp x_i=F_i$ for all~$i$. Fix~$F\subseteq H$. A deviation specifies actions~$d_i\notin F_i$ for players in a nonempty set~$D$. Its possible outside completions are
\begin{equation*}
 P_F(d)=\{p\in E:p_i=d_i\ (i\in D),\ p_j\in F_j\ (j\notin D)\}\,.
\end{equation*}
Call~$d$ \emph{minimal} if~$P_F(d)\ne\varnothing$ and~$P_F(d|_{D'})=\varnothing$ for all~$D'\subsetneq D$. Deleting a prescription frees that player to choose any action in the original support. In particular~$P_F(\varnothing)=\varnothing$. This groups the minimal excluded profiles of~\cite[Appendix~H]{ALM} by their actions outside~$F$.

\begin{theorem}\label{wt:criterion}
For fixed positive~$w$, condition~\eqref{wt:W} holds if and only if
\begin{equation}\label{wt:rates}
 \int_X\sum_{i\in D}w_{i,d_i}r_{i,d_i}(x)\,d\mu(x)<0
\end{equation}
for every rectangle~$F\subseteq H$, every minimal deviation~$d$ from~$F$, and every ergodic invariant probability~$\mu$ with~$\mu(X_F^\circ)=1$. If all these inequalities hold, their left-hand sides have a common strictly negative upper bound.
\end{theorem}

Near an intersection of faces, several outside monomials may vanish at different rates. To distinguish the ones that still contribute to growth, we keep their relative sizes as additional coordinates.

\begin{proof}
\emph{The boundary of the normalized graph.}
For~$Z_w(x)>0$ put~$y_p=m_p(x)/Z_w(x)$. Let~$Y$ be the closure of this graph in~$X\times\Delta(E)$ and put
\begin{equation*}
 Y_0=Y\cap(K\times\Delta(E)),\qquad R(x,y)=\sum_{p\in E} y_p f_p(x)\,.
\end{equation*}
The set~$Y_0$ is nonempty, since fully mixed points approach every point of~$K$. Adjoin to~\eqref{rd} the equations
\begin{equation}\label{aug}
 \dot y_p=y_p\big(f_p(x)-R(x,y)\big)\,.
\end{equation}
The flow~$\flow_t$ of this polynomial vector field preserves the graph by~\eqref{cocycle}, hence also~$Y$ and~$Y_0$. On the graph,
\begin{equation}\label{wt:identity}
 \log\frac{Z_w(\varphi_T x)}{Z_w(x)}=\int_0^T R(\flow_s(x,y))\,ds\,.
\end{equation}
The integral extends continuously to~$Y_0$ for each fixed~$T$.

Let~$b$ be the maximum of~$\int R\,d\nu$ over invariant probabilities on~$Y_0$. Compactness and ergodic decomposition give an ergodic maximizer. Condition~\eqref{wt:W} implies~$Tb\le\log\kappa$ by passing to the boundary in~\eqref{wt:identity} and integrating. Conversely, for any~$\ell>b$ there is a time~$T>0$ for which the average of~$R$ over~$[0,T]$ is strictly below~$\ell$ everywhere on~$Y_0$. Otherwise we could take orbit segments of lengths tending to infinity with averages at least~$\ell$. Any weak limit of their empirical measures would be invariant and would have average at least~$\ell$. By continuity and compactness the strict bound persists on a neighborhood of~$Y_0$ in~$Y$. Every graph point with sufficiently small~$Z_w$ belongs to that neighborhood. Thus~$b<0$ gives~\eqref{wt:W} by choosing~$b<\ell<0$.

\emph{Which monomials survive.}
We use a basic identity for a coordinate~$v\in[0,1]$ with~$\dot v=vg$, where~$g$ is bounded. If~$v>0$ almost everywhere for an invariant probability, then~$g$ has mean zero. Indeed, invariance applied to~$\log(v+\epsilon)$ gives zero mean for~$vg/(v+\epsilon)$. Dominated convergence as~$\epsilon\downarrow0$ proves the identity without assuming integrability of~$\log v$.

Let~$\nu$ be an ergodic invariant probability on~$Y_0$ and~$\mu$ its projection to~$X$. This projection is ergodic. Since supports are invariant, there are fixed sets~$F\subseteq H$ and~$\varnothing\ne P\subseteq E$ with~$x\in X_F^\circ$ and~$\supp y=P$ almost surely. For~$p\in P$ put~$D=\{i:p_i\notin F_i\}$ and~$d=p|_D$. If some~$q\in P_F(d|_{D'})$ existed for~$D'\subsetneq D$, approach such a point~$(x,y)$ along the graph. Since~$y_p>0$, both~$m_p$ and~$m_q$ are eventually positive. Their factors on~$D'$ cancel in~$m_p/m_q$, the remaining denominator has a positive limit, and a numerator factor vanishes for every~$i\in D\setminus D'$. Thus~$m_p/m_q\to0$, contradicting~$y_p>0$. This proves minimality of~$d$.

Apply the zero-mean identity first to~$y_p$ in~\eqref{aug} and then to each~$x_{j,p_j}$ with~$j\notin D$. This gives
\begin{equation}\label{wt:mean}
 \int R\,d\nu=\int f_p\,d\mu
 =\int\sum_{i\in D}w_{i,d_i}r_{i,d_i}\,d\mu\,.
\end{equation}

\emph{Realizing each minimal deviation.}
Conversely, fix~$F,d,\mu$ as in the theorem. For~$x\in X_F^\circ$ define
\begin{equation*}
 b_p(x)=\one_{\{p\in P_F(d)\}}\prod_{j\notin D}x_{j,p_j}^{w_{j,p_j}},\qquad
 y_p(x)=\frac{b_p(x)}{\sum_{q\in E}b_q(x)}\,.
\end{equation*}
Replace~$x_i$ by~$(1-\epsilon)x_i+\epsilon\mathbf e_{d_i}$ for~$i\in D$, where~$\mathbf e_{d_i}$ is the pure action~$d_i$. By minimality, precisely the outside profiles in~$P_F(d)$ have positive mass. Their common factor from~$D$ cancels in the normalization. Letting~$\epsilon\downarrow0$ gives~$(x,y(x))\in Y_0$. This measurable graph intertwines the two flows, since all~$f_p$ with~$p\in P_F(d)$ have identical contributions from~$D$, which cancel in~\eqref{aug}. The pushforward of~$\mu$ is therefore ergodic and invariant and satisfies~\eqref{wt:mean}. The maximum of the averages in~\eqref{wt:rates} is exactly~$b$. This proves the criterion and the uniform bound.
\end{proof}

\subsection{The worst local growth exponent}

Let~$\Lambda(w)$ be the infimum of the real numbers~$\ell$ for which there exist~$C,\delta>0$ with
\begin{equation}\label{exponent}
 Z_w(\varphi_t x)\le C e^{\ell t}Z_w(x)\qquad(t\ge0,\ Z_w(x)<\delta)\,.
\end{equation}
Only the initial state is required to lie in the specified neighborhood. In particular the estimate must continue to hold after any exit.

\begin{theorem}\label{rate}
With~$F,d,\mu$ ranging over the triples in Theorem~\ref{wt:criterion},
\begin{equation*}
 \Lambda(w)=\max_{F,d,\mu}\int_X\sum_{i\in D}w_{i,d_i}r_{i,d_i}\,d\mu\,.
\end{equation*}
When~$\Lambda(w)<0$, the supremum of the admissible exponential decay rates in Lemma~\ref{wt:trapping} is~$-\Lambda(w)$.
\end{theorem}
\begin{proof}
Let~$b$ be the maximum of~$\int R\,d\nu$ over invariant probabilities on~$Y_0$, as in the preceding proof. If~\eqref{exponent} holds, pass to~$Y_0$ in~\eqref{wt:identity} at a fixed time~$t$ and integrate against a maximizing measure. We obtain~$tb\le\log C+\ell t$ for every~$t>0$, so~$b\le\ell$.

For any~$\ell>b$, the finite-time average argument above gives~$T,\delta>0$ such that the ratio in~\eqref{wt:identity} is at most~$e^{\ell T}$ whenever~$0<Z_w(x)<\delta$. Iterate at multiples of~$T$ as long as the starting value of each step is below~$\delta$. Between grid points, \eqref{cocycle} gives an additional factor of at most~$e^{(B_0+|\ell|)T}$ relative to~$e^{\ell t}$, with~$B_0$ as in Lemma~\ref{wt:trapping}. If~$\ell\le0$, iteration continues indefinitely. If~$\ell>0$ and there is a first grid time~$kT$ with~$Z_w(\varphi_{kT}x)\ge\delta$, then~$e^{\ell kT}Z_w(x)\ge\delta$. For all later times use~$Z_w\le|E|$ and the extra factor~$|E|/\delta$. Thus~\eqref{exponent} holds for every~$\ell>b$.
\end{proof}

The maximum over measures is attained. We make no claim that~\eqref{exponent} holds at the infimum~$\ell=\Lambda(w)$. In particular~$\Lambda(w)=0$ rules out~\eqref{wt:W} for these weights but leaves open whether~$K$ attracts a neighborhood.

\subsection{Polynomial certificates for rational games}

Adding a derivative along the flow leaves invariant averages unchanged. This is the basis of the auxiliary function method~\cite{TGD} and its polynomial formulation~\cite{Lakshmi}. Here the normalized graph provides a compact boundary on which a strict bound can be expressed by a first-order formula over the reals.

\begin{proposition}\label{wt:semidecision}
Suppose the payoffs and positive weights are rational. Write~$\mathcal L$ for differentiation along the augmented vector field~\eqref{rd}, \eqref{aug}. Then~\eqref{wt:W} holds if and only if some polynomial~$P(x,y)$ with rational coefficients satisfies
\begin{equation*}
 R+\mathcal L P<0\qquad\text{on }Y_0\,.
\end{equation*}
Existence of a certificate of any prescribed degree bound is decidable. For rational games there are semidecision procedures both for~\eqref{wt:W} at specified positive rational weights and for existence of any positive real weights satisfying~\eqref{wt:W}.
\end{proposition}
\begin{proof}
Integrating the strict inequality against invariant probabilities gives sufficiency. For necessity choose~$T$ with strictly negative time averages on~$Y_0$ and set
\begin{equation*}
 P_T(z)=\frac1T\int_0^T(T-s)R(\flow_s z)\,ds,\qquad z=(x,y)\,.
\end{equation*}
Differentiation along the flow and integration by parts give
\begin{equation*}
 R(z)+\mathcal L P_T(z)=\frac1T\int_0^T R(\flow_s z)\,ds<0\qquad(z\in Y_0)\,.
\end{equation*}
The finite-time flow is smooth on a neighborhood of the compact invariant set~$Y_0$. A smooth cutoff extends~$P_T$ to a closed box without changing it near~$Y_0$. Approximate in~$C^1$ by multivariate Bernstein polynomials and then approximate the coefficients by rationals. The vector field is bounded on~$Y_0$, so the uniform strict margin survives both approximations.

Positive rational powers on the nonnegative half-line have semialgebraic graphs. The operation of taking the closure in the definition of~$Y$ also has a first-order description. At fixed degree, quantify existentially over real coefficients and universally over points of~$Y_0$, then apply real quantifier elimination. Strictness on a compact set ensures that any feasible real coefficients can be replaced by rational ones.

Enumerating the degree bounds gives the first procedure. For the second, the triples in Theorem~\ref{rate} are independent of~$w$ and the growth rates are bounded. The maximum is therefore Lipschitz in~$w$. If a positive real weight vector works, some nearby rational one does too. Interleaving the searches over rational weights and degree bounds proves the assertion. Neither search is required to halt on negative instances.
\end{proof}

\section{Linear programs for the weights}\label{sec:lp}

Theorem~\ref{rate} involves invariant measures on many different faces. Their averages satisfy finitely many linear constraints on each face. In a bimatrix game these constraints suffice to compute the exact exponent, even though the joint distributions satisfying them may be correlated.

\subsection{A bound using joint distributions}

For a pure profile~$p$, write~$r_{ia}(p)=u_i(a,p_{-i})-u_i(p)$. For each rectangle~$F\subseteq H$ put
\begin{equation}\label{moments}
 \PP_F=\left\{\pi\in\Delta(F):
 \sum_{p\in F}\pi_p r_{ia}(p)=0\quad(i=1,\ldots,N,\ a\in F_i)\right\}.
\end{equation}
Zero probabilities are allowed, including zero marginals on some actions of~$F$. For the same rectangles and minimal deviations as in Theorem~\ref{rate}, set
\begin{equation}\label{upper}
 B(w)=\max_{\substack{F,d\\ \pi\in\PP_F}}
 \sum_{p\in F}\pi_p\sum_{i\in D}w_{i,d_i}r_{i,d_i}(p)\,.
\end{equation}
Empty polytopes are omitted. Each singleton rectangle in~$H$ admits a minimal deviation, and its point mass satisfies~\eqref{moments}.

\begin{proposition}\label{poly}
For every positive~$w$ we have~$\Lambda(w)\le B(w)$. For rational payoffs, finitely many rational linear programs decide whether~$B(w)<0$ for some positive~$w$.
\end{proposition}
\begin{proof}
For~$\mu$ as in Theorem~\ref{rate}, put~$\pi_p=\int\prod_i x_{i,p_i}\,d\mu(x)$. By multiaffinity, $\sum_p\pi_p r_{ia}(p)=\int r_{ia}\,d\mu$. The latter vanishes for~$a\in F_i$ by the zero-mean identity. Thus~$\pi\in\PP_F$ and its objective value is the corresponding average in Theorem~\ref{rate}.

For fixed weights the maximum on each nonempty polytope is attained at a vertex. Enumerating its rational vertices leaves finitely many homogeneous strict linear inequalities in the weights. Scaling all weights together permits a lower bound of one on each weight and an upper bound of~$-1$ on every objective value at these vertices.
\end{proof}

\subsection{An exact formula for bimatrix games}

Let~$U,V$ be the row and column payoff matrices. Write~$s_a=w_{1a}$ and~$t_b=w_{2b}$. A \emph{cavity} of~$H$ is a two-by-two subgame with precisely one profile outside~$H$~\cite[Definition~3.1]{BP}. We index it by~$(i,j;a,b)$ with
\begin{equation*}
 (i,j),(a,j),(i,b)\in H,\qquad (a,b)\in E\,.
\end{equation*}
There are two kinds of single-player losses and one joint contribution. Collect their signed values in
\begin{equation}\label{forms}
 \begin{aligned}
 \RR&=\{s_a(U_{aj}-U_{ij}):(i,j)\in H,\ (a,j)\in E\}\,,\\
 \CC&=\{t_b(V_{ib}-V_{ij}):(i,j)\in H,\ (i,b)\in E\}\,,\\
 \DD&=\{s_a(U_{aj}-U_{ij})+t_b(V_{ib}-V_{ij}):(i,j;a,b)\text{ is a cavity}\}\,.
 \end{aligned}
\end{equation}

\begin{theorem}\label{bimat}
In every bimatrix game,
\begin{equation*}
 \Lambda(w)=B(w)=\max(\RR\cup\CC\cup\DD)\,.
\end{equation*}
In particular, fixed positive weights satisfy~\eqref{wt:W} if and only if every cavity satisfies
\begin{equation}\label{cavity}
 s_a(U_{aj}-U_{ij})+t_b(V_{ib}-V_{ij})<0\,.
\end{equation}
\end{theorem}

\begin{proof}
Each number in~\eqref{forms} occurs in Theorem~\ref{rate} at the point mass on~$(i,j)$ with a minimal deviation by one or both players. Hence their maximum~$b_*$ is at most~$\Lambda(w)$. By Proposition~\ref{poly} it suffices to show~$B(w)\le b_*$.

Take~$F=I\times J\subseteq H$ and~$\pi\in\PP_F$ with marginals~$x,y$. The equalities in~\eqref{moments} read
\begin{equation}\label{marginals}
 (Uy)_i=\sum_{k,l}\pi_{kl}U_{kl}\quad(i\in I),\qquad
 (x^\T V)_j=\sum_{k,l}\pi_{kl}V_{kl}\quad(j\in J)\,.
\end{equation}
Averaging the first equality over~$x$ and the second over~$y$ shows that replacing~$\pi$ by~$x\otimes y$ preserves both expected payoffs. Each unilateral alternative depends only on the opponent's marginal, so the replacement also preserves every average growth rate. For example,
\begin{equation*}
 \sum_{k,l}\pi_{kl}r_{1a}(k,l)=\sum_{i\in I,\,j\in J}x_i y_j(U_{aj}-U_{ij})\,.
\end{equation*}

If the minimal deviation prescribes both~$a$ and~$b$, then~$(a,b)\in E$ and minimality gives~$(a,j),(i,b)\in H$ for every~$(i,j)\in F$. Its objective in~\eqref{upper} is an average of cavity values and is at most~$b_*$.

Suppose only the row action~$a$ is prescribed. Choose~$b\in J$ with~$(a,b)\in E$. For a fixed~$j\in J$ with~$(a,j)\in E$, all terms~$s_a(U_{aj}-U_{ij})$ belong to~$\RR$. If instead~$(a,j)\in H$, each~$(i,j;a,b)$ is a cavity. Average its value over~$i$ with weights~$x_i$. The column term cancels because~$(x^\T V)_b=(x^\T V)_j$ by~\eqref{marginals}, even if~$y_b=0$. In either case,
\begin{equation*}
 s_a\sum_{i\in I}x_i(U_{aj}-U_{ij})\le b_*\,.
\end{equation*}
Averaging over~$y_j$ proves the bound. The same reasoning with the players exchanged covers a single column action. This proves the formula. All values in~$\RR$ and~$\CC$ are strictly negative because every weak improvement from~$H$ stays in~$H$. Thus only the cavities can prevent strict contraction.
\end{proof}

For unit weights, \eqref{cavity} is the strict form of pseudoconvexity. The condition of Biggar and Papadimitriou~\cite[Definitions~3.2--3.3 and Theorem~3.6]{BP} permits equality and gives attraction. If all cavity sums are nonpositive and one vanishes, Theorem~\ref{bimat} gives~$\Lambda(\one)=0$. This explains the different roles of equality in attraction and in fixed-time contraction.

\subsection{When a cavity sum vanishes}

For clarity, write
\begin{equation*}
 \Phi((i,j),(a,b))=U_{aj}-U_{ij}+V_{ib}-V_{ij}
\end{equation*}
for the sum of the two unilateral gains. The next estimate gives a quantitative form of the attraction conclusion of~\cite[Theorem~3.6]{BP} that also covers zero cavity sums.

\begin{proposition}\label{weak}
Suppose~$\Phi((i,j),(a,b))\le0$ for every cavity~$(i,j;a,b)$. There are constants~$\epsilon,c>0$ such that, for~$Z(x)\le\epsilon$,
\begin{equation}\label{weakbound}
 Z(\varphi_t x)\le
 \frac{Z(x)}{\big(1+ct\sqrt{Z(x)}\big)^2}\qquad(t\ge0)\,.
\end{equation}
\end{proposition}
\begin{proof}
We use the rectangle pairing in the proof of~\cite[Theorem~3.6]{BP} and keep track of the masses adjacent to a cavity with zero coefficient. Write~$z_{ij}=x_{1,i}x_{2,j}$. By~\eqref{rd},
\begin{equation*}
 \dot Z=\sum_{p\in E}\sum_{h\in A}z_p z_h\Phi(h,p)\,.
\end{equation*}
Terms with~$h\in E$ contribute~$O(Z^2)$ in total. For~$p=(a,b)\in E$ and~$h=(i,j)\in H$ sharing a row or a column, the coefficient is strictly negative since~$H$ is a sink. Otherwise consider the two crossed profiles~$v=(a,j)$ and~$v'=(i,b)$. We have~$z_p z_h=z_v z_{v'}$.

If both crossed profiles lie in~$H$, the coefficient is nonpositive by hypothesis. If both lie in~$E$, the term is~$O(Z^2)$. If only~$v$ lies in~$E$, pair the term with that indexed by~$(v,v')$. The combined coefficient is
\begin{equation*}
 \Phi(h,p)+\Phi(v',v)=U_{aj}-U_{ij}+U_{ab}-U_{ib}<0\,.
\end{equation*}
Each difference is a loss on leaving~$H$. If only~$v'$ lies in~$E$, the analogous pairing gives two column losses. These pairings are involutions without fixed points.

For~$0<Z\le 1/2$, choose~$p\in E$ and~$h\in H$ maximizing their respective masses. Then
\begin{equation*}
 z_p\ge Z/|E|,\qquad z_p z_h\ge c_0 Z,\qquad c_0=(2|E||H|)^{-1}\,.
\end{equation*}
For~$Z<c_0$ the two crossed profiles cannot both be outside. Unless the pair defines a cavity, its contribution, after pairing if necessary, is bounded above by a negative constant times~$Z$. In the cavity case one crossed profile has mass at least~$\sqrt{c_0 Z}$. It is in~$H$ and adjacent to~$p$, so the corresponding single-player loss contributes at most~$-c_1 Z^{3/2}$ for some~$c_1>0$. There are only finitely many coefficients. Absorbing the~$O(Z^2)$ terms now gives~$\dot Z\le-2cZ^{3/2}$ for small~$Z$. This region is forward invariant. Integrating the inequality for~$Z^{-1/2}$ proves~\eqref{weakbound} for positive~$Z$, and~$K$ is invariant.
\end{proof}

The order~$t^{-2}$ in~\eqref{weakbound} is sharp when ties are allowed. In a two-by-two game let both payoffs be~$-1$ at~$(2,2)$ and zero everywhere else. The three remaining profiles communicate by ties and form a sink with one zero cavity sum. On the invariant diagonal~$p=x_{1,2}=x_{2,2}$ we have
\begin{equation*}
 \dot p=-p^2(1-p),\qquad Z=p^2\,.
\end{equation*}
For~$0<p(0)<1$ we have~$p(t)\to0$ and~$(1/p)'=1-p\to1$. Thus~$Z(\varphi_t x)\sim t^{-2}$ even for arbitrarily small positive initial errors.

\subsection{Normalization and infeasibility}

Scaling all weights by the same positive factor scales~$\Lambda$ by that factor. We therefore compare decay rates under a common normalization.

\begin{corollary}\label{opt}
For explicitly given rational bimatrix payoffs one can decide the existence of positive weights satisfying~\eqref{wt:W} and compute
\begin{equation*}
 \sup\big\{-\Lambda(w):w>0,\ \textstyle\sum_a s_a+\sum_b t_b=1\big\}
\end{equation*}
in time polynomial in the input bit length.
\end{corollary}
\begin{proof}
For feasibility impose~$s_a,t_b\ge1$ and replace the strict upper bound in~\eqref{cavity} by~$-1$ with a weak inequality. This is equivalent by homogeneity. For the normalized value solve
\begin{equation}\label{lp}
 \begin{aligned}
 &\text{maximize} &&\eta\\
 &\text{subject to} &&s_a,t_b\ge0,\qquad \sum_a s_a+\sum_b t_b=1\,,\\
 &&&\ell(w)\le-\eta\qquad\text{for every form~$\ell$ in~\eqref{forms}}\,.
 \end{aligned}
\end{equation}
The maximum of the finitely many forms extends continuously to the closed simplex. Any solution with zero weights can be approached by mixing it with the uniform positive vector. Thus~\eqref{lp} computes the supremum over positive weights without assigning a meaning to zero powers on the boundary. If the value is positive, any smaller positive rate can be achieved by strictly positive weights and a suitable neighborhood.

The graph and its sink components can be computed in polynomial time. There are~$O(|A|^2)$ inequalities, with coefficient bit lengths polynomial in the input bit length. The conclusion follows from polynomial-time solvability of rational linear programming.
\end{proof}

There is also a short witness to failure of the feasibility test. Use one vertex per action, keeping the players' actions distinct. If the two coefficients of a cavity inequality are nonnegative, that cavity alone excludes positive weights. If they are nonpositive and at least one is negative, the inequality is automatic. Each remaining inequality has the form~$w_j>\gamma_{ij}w_i$ with~$\gamma_{ij}>0$. Draw the edge~$i\to j$ with gain~$\gamma_{ij}$, allowing parallel edges.

\begin{proposition}\label{cycle}
In the absence of a cavity with two nonnegative coefficients, positive weights satisfying~\eqref{wt:W} exist exactly when every simple directed cycle has gain product strictly less than one.
\end{proposition}
\begin{proof}
Necessity follows by multiplying the strict inequalities around a cycle. Conversely, increase all gains by a common factor~$1+\epsilon>1$ so small that each simple cycle product remains below one. Let~$w_j$ be the maximum product of the increased gains along walks ending at~$j$, including the empty walk. Deleting any cycle increases the product, so a finite maximum exists. Appending one edge to a maximizing walk gives~$w_j\ge(1+\epsilon)\gamma_{ij}w_i$, as required.
\end{proof}

For rational payoffs, multiplication and comparison suffice. For each starting vertex, compute maximum products to every endpoint successively for lengths from one to the total number of actions. A nonempty closed walk of product at least one contains a simple cycle of product at least one. Such a cycle or a single offending cavity certifies infeasibility.

\section{A hierarchy of finite linear tests}\label{sec:levels}

We return to~$N$ players. Near~$K$, an action with very small initial probability may take a long time to affect play. We allow for this delay by asking for constants~$r,\lambda>0$ and~$0<\theta<1$ such that
\begin{equation}\label{holder}
 Z(x)\le r\quad\Longrightarrow\quad
 Z(\varphi_t x)\le Z(x)^\theta e^{-\lambda t}\qquad(t\ge0)\,.
\end{equation}
The exponent~$\theta$ weakens the dependence on the initial error while preserving exponential decay in time. We will derive~\eqref{holder} from a bound on the time a backward orbit can spend near~$K$.

\subsection{A differential inclusion for logarithmic coordinates}

Call a support rectangle~$F$ \emph{crossing} if~$F\setminus H\ne\varnothing$. Put~$J_F=\{(i,a):a\in F_i\}$ and~$g_F=(r_{ia})_{(i,a)\in J_F}$. Along a backward orbit~$x(t)=\varphi_{-t}x(0)$ in~$X_F^\circ$, the logarithmic coordinates satisfy
\begin{equation}\label{log}
 q_{ia}=-\log x_{ia},\qquad
 q'=g_F(x)=\sum_{p\in F}\Big(\prod_i x_{i,p_i}\Big)g_F(p)\,.
\end{equation}
Rescaling time and the logarithmic coordinates by the same factor preserves the velocity formula. On a large scale, only actions whose rescaled coordinates are close to zero can carry appreciable probability.

For~$q\in\R_+^{J_F}$ define
\begin{equation*}
 D_F(q)=\min_{p\in F\setminus H}\sum_i q_{i,p_i},\qquad
 U_i(q)=\{a\in F_i:q_{ia}=0\},\qquad U(q)=\prod_i U_i(q)\,.
\end{equation*}
Here~$\R_+=[0,\infty)$. For the unscaled coordinates, $D_F$ is minus the logarithm of the largest outside profile probability. Consider a locally Lipschitz path~$q:[0,\infty)\to\R_+^{J_F}$ satisfying
\begin{equation*}\tag{T1}\label{path}
 \begin{gathered}
 \min_{a\in F_i} q_{ia}(s)=0\quad(1\le i\le N),\qquad
 D_F(q(0))=1,\qquad D_F(q(s))\ge1\quad(s\ge0)\,,\\
 q'(s)\in\conv\{g_F(p):p\in U(q(s))\}\qquad\text{for almost every }s\,.
 \end{gathered}
\end{equation*}
The active rectangle~$U(q(s))$ lies in~$H$, since any outside profile in it would have cost zero. The convex hull allows all joint distributions on the active rectangle. Section~\ref{sec:three} will show how this freedom can produce paths that do not describe the behavior of the flow.

\begin{lemma}\label{bridge}
If~$B(w)<0$ for some positive~$w$, no crossing rectangle supports a path satisfying~\eqref{path}. In a bimatrix game this conclusion holds whenever some positive weights satisfy~\eqref{wt:W}.
\end{lemma}
\begin{proof}
At a differentiability time~$s>0$ each zero coordinate has derivative zero. Thus any distribution~$\pi$ representing the velocity in~\eqref{path} belongs to~$\PP_{U(q(s))}$ by~\eqref{moments}. Consider the weighted cost
\begin{equation*}
 D_{F,w}(q)=\min_{p\in F\setminus H}\sum_i w_{i,p_i}q_{i,p_i}\,.
\end{equation*}
For a minimizing profile~$p$, the prescriptions~$d_i=p_i$ on~$D=\{i:p_i\notin U_i(q)\}$ are minimal relative to~$U(q)$. Otherwise one could delete one or more positive-cost prescriptions, fill all free positions with zero-cost actions and still obtain an outside profile in~$F$.

At times when the cost and all coordinates are differentiable, every minimizing term has the same derivative as the minimum. Consequently, almost everywhere,
\begin{equation*}
 \frac{d}{ds}D_{F,w}(q(s))=
 \sum_{i\in D}w_{i,p_i}\sum_{z\in U(q(s))}\pi_z r_{i,p_i}(z)
 \le B(w)<0\,.
\end{equation*}
This contradicts~$D_{F,w}\ge(\min_{ia}w_{ia})D_F\ge\min_{ia}w_{ia}$ on the whole half-line. The bimatrix assertion follows from Theorem~\ref{bimat}.
\end{proof}

\subsection{Finite levels}

Fix an integer~$L\ge1$ strictly greater than~$\max_{i,a,p}|r_{ia}(p)|$ over pure profiles~$p$. For each integer~$n>2NL$, level~$n$ asks whether the following constraints hold on some crossing rectangle~$F$.

Take nonnegative vectors~$q^0,\ldots,q^{n^2}$ indexed by~$J_F$, at times~$s_j=j/n$. Impose all conditions in the first line of~\eqref{path} at the grid points and the bound~$q_{ia}^0\le3+2Ln$. For each~$0\le j<n^2$ choose a nonempty rectangle~$R^j=\prod_i R_i^j\subseteq F\cap H$ such that
\begin{equation*}\tag{T2}\label{grid}
 \begin{aligned}
 q_{ia}^j&\le 2L/n &&(a\in R_i^j)\,,\\
 n(q^{j+1}-q^j)&\in\conv\{g_F(p):p\in R^j\}\,.
 \end{aligned}
\end{equation*}
A level is feasible if one choice works. For rational payoffs this is a finite collection of rational linear feasibility problems. Enumerate the rectangles, an action realizing each zero minimum and an outside profile realizing the initial cost one. Require every outside cost to be at least one at each grid point. Express the velocity in each step by convex coefficients in a simplex. The number of choices can be large, and we impose no bound on the level at which infeasibility must occur.

\begin{lemma}\label{layers}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
 \item Some crossing rectangle supports a solution of~\eqref{path}.
 \item Every level is feasible.
 \item Arbitrarily large levels are feasible.
\end{enumerate}
\end{lemma}
\begin{proof}
Sample a solution on the grid. Its speed in the maximum norm is at most~$L$. On each grid interval, let~$R_i^j$ consist of all actions of player~$i$ whose coordinates vanish somewhere on that interval. Their coordinates at its left endpoint are at most~$L/n$. The product of these sets lies in~$H$, since an outside profile in the product would have cost at most~$NL/n<1$ there. Averaging the velocities gives~\eqref{grid}.

If an initial coordinate exceeds~$3+2Ln$, translate that coordinate down by a constant over~$[0,n]$ so that it starts at the cap. It stays at least~$3+Ln$, so it cannot create a zero coordinate or an outside cost below one. No initial minimizing profile uses that coordinate. This proves (i) implies (ii), and (ii) implies (iii).

Now take feasible levels tending to infinity. Pass to a subsequence with fixed~$F$, a fixed minimizing outside profile at time zero and each initial coordinate converging in~$[0,\infty]$. Delete the actions with infinite limit. Every player retains at least one action, and all actions of the minimizing outside profile remain. The resulting rectangle~$F'$ is crossing. The speed bound ensures that, on any compact time interval, deleted actions eventually occur in no~$R_i^j$. For~$p\in F'$ the restriction of~$g_F(p)$ to the surviving coordinates is~$g_{F'}(p)$.

Linearly interpolate the remaining coordinates. By the speed bound, a diagonal subsequence converges uniformly on compact intervals to a Lipschitz path. The first line of~\eqref{path} passes to the limit by the vanishing mesh size. Fix a differentiability time~$s>0$. All coordinates positive at~$s$ are bounded below by a common positive constant on a small interval about~$s$. For large levels those coordinates cannot be selected on any grid step inside that interval. On a smaller interval every secant velocity therefore belongs to the fixed closed convex hull generated by~$U(q(s))$. First pass to the limit along the subsequence and then take secants tending to the derivative at~$s$. This proves (i).
\end{proof}

\subsection{From an infeasible level to an exponential estimate}

\begin{theorem}\label{finite}
If some level is infeasible, then~\eqref{holder} holds. The same constants work for all sufficiently small payoff perturbations, with~$H$ held fixed in the definition of~$Z$. For rational payoffs one can compute rational~$r,\lambda,\theta$ from an infeasible level. In particular~$K$ is attracting and is a minimal attractor for the original game.
\end{theorem}
\begin{proof}
\emph{A positive margin.}
Fix an infeasible level~$n$. In every linear problem at this level allow each scalar equality and inequality a violation of at most~$\delta$. Keep the convex coefficients in their exact simplices. In particular the velocity in~\eqref{grid} has an allowed error of~$\delta$ in each coordinate. Some rational~$0<\delta<1/4$ leaves all these problems infeasible. Otherwise, along a sequence of tolerances tending to zero we could fix one of the finitely many choices. The initial cap and the finite number of bounded velocity steps bound every variable, giving an exact solution by compactness. For rational data, successive halving and linear feasibility tests find such a margin. Decrease it further if needed so that
\begin{equation}\label{margin}
 2NL/n<\beta,\qquad \beta=1-\delta/2\,.
\end{equation}

\emph{Passage in backward time.}
Let~$m=\sum_i|A_i|$. Choose an integer~$s_0\ge1$ such that
\begin{equation}\label{errors}
 \frac{\log m}{s_0}<\min\{\delta/2,2L/n\},\qquad
 \frac{\log |A|}{s_0}<\delta/2,\qquad
 2Lm e^{-s_0 L/n}<\delta/2\,.
\end{equation}
We claim that whenever~$Z(x)=e^{-s}$ with~$s\ge s_0$, there is a time~$t\in[0,ns]$ such that
\begin{equation}\label{exit}
 -\log Z(\varphi_{-t}x)=\beta s\,.
\end{equation}
We prove the claim also for perturbed games whose pure growth rates differ by less than~$\delta/2$ from the original ones and remain bounded by~$L$ in absolute value.

If there were no such time, the height~$-\log Z$ would stay above~$\beta s$ throughout the interval. On the actual support rectangle~$F$ define
\begin{equation*}
 Q_{ia}(u)=-s^{-1}\log(\varphi_{-su}x)_{ia}\qquad(0\le u\le n)\,.
\end{equation*}
The rescaled velocity has norm at most~$L$ by~\eqref{log}. Each player's minimum lies between zero and~$(\log m)/s$, since some action has probability at least~$1/m$. Each outside profile has probability at most~$Z$, and at time zero at least one has probability at least~$Z(x)/|A|$. Hence
\begin{equation*}
 D_F(Q(u))\ge\beta,\qquad 1\le D_F(Q(0))\le1+\frac{\log |A|}{s}\,.
\end{equation*}
Apply the same initial cap as in Lemma~\ref{layers}. A translated coordinate stays above~$3$, so the displayed bounds, the required minima and the velocities are preserved.

On each grid step select all actions whose coordinates at the left endpoint are at most~$2L/n$. Each player has such an action by~\eqref{errors}, and the selected rectangle lies in~$H$ by~\eqref{margin}. Every omitted action has original rescaled coordinate greater than~$L/n$ throughout the step. Thus the actual product distribution puts at most~$m e^{-sL/n}$ mass outside the rectangle. Conditioning on the rectangle changes the velocity in~\eqref{log} by at most~$2Lm e^{-sL/n}$ in the maximum norm. Replacing perturbed pure growth rates by the original ones costs less than another~$\delta/2$. Averaging the conditional distribution over the step now satisfies the relaxed velocity constraints. The grid minima and outside costs also meet the relaxed bounds, contradicting infeasibility. This proves~\eqref{exit}.

\emph{Iteration in forward time.}
The passage estimate can now be iterated as in the halving argument of~\cite[Section~5.1]{YuanSunThreshold}, here with the factor~$\beta$ determined by the feasibility margin. For~$Z(x)>0$ set~$s(t)=-\log Z(\varphi_t x)$. Each outside monomial with positive mass has logarithmic derivative bounded by~$NL$ in absolute value, so~$|s'|\le NL$. If~$s(0)>(1+NLn)s_0$, the height cannot reach~$s_0$. A first hitting time would exceed~$ns_0$ by the speed bound, but applying~\eqref{exit} there would give an earlier height of~$\beta s_0<s_0$.

Starting at any forward time~$t$, apply~\eqref{exit} repeatedly toward time zero. Each complete interval multiplies the height by~$\beta$, so only finitely many intervals can be complete. The last interval, possibly truncated at time zero, takes at most~$n$ times its starting height. Summing the durations and using the speed bound on the last interval gives
\begin{equation*}
 t\le\frac{n}{1-\beta}s(t),\qquad s(0)\le(1+NLn)s(t)\,.
\end{equation*}
Averaging the resulting lower bounds on~$s(t)$ and exponentiating proves~\eqref{holder} with
\begin{equation}\label{constants}
 \theta=\frac{1}{2(1+NLn)},\qquad
 \lambda=\frac{1-\beta}{2n},\qquad
 r=3^{-(1+NLn)s_0}\,.
\end{equation}
Indeed~$3>e$ ensures the strict starting inequality. If~$Z(x)=0$, support invariance suffices. The integer~$s_0$ can be found using rational upper bounds in~\eqref{errors}, for example~$\log k\le k$ and~$e^{-v}\le2^{-\lfloor v\rfloor}$ for~$v\ge0$. Finally, small payoff perturbations preserve the required bounds on pure growth rates. Compactness gives uniform attraction to~$K$, and Lemma~\ref{minimal} gives minimality for the original sink.
\end{proof}

\begin{corollary}\label{chain}
In a bimatrix game,
\begin{equation*}
 \eqref{wt:W}\text{ for }w=\one
 \ \Longrightarrow\
 \eqref{wt:W}\text{ for some }w>0
 \ \Longrightarrow\
 \text{an infeasible level}
 \ \Longrightarrow\ \eqref{holder}\,.
\end{equation*}
\end{corollary}
\begin{proof}
The middle implication follows from Theorem~\ref{bimat} and Lemmas~\ref{bridge} and~\ref{layers}. The last is Theorem~\ref{finite}.
\end{proof}

For any number of players there is also a direct implication from~\eqref{wt:W} to~\eqref{holder}. Let~$a=\min_{i,b}w_{ib}$ and~$b_*=\max_{i,b}w_{ib}$. Each outside product is at most~$Z$ and each weighted monomial is at most~$Z_w$. Hence
\begin{equation*}
 Z_w\le |E|Z^a,\qquad Z\le |E|Z_w^{1/b_*}\,.
\end{equation*}
Lemma~\ref{wt:trapping} gives~$Z(\varphi_t x)\le C e^{-ct/b_*}Z(x)^{a/b_*}$ near~$K$ for a constant~$C$. Taking~$\theta=a/(2b_*)$ and decreasing~$r$ absorbs~$C$. Section~\ref{sec:three} shows that this estimate can hold even when the finite tests fail to certify it.

Uniform attraction alone cannot guarantee an infeasible level. For example, in the critical four-by-four games of~\cite[Theorem~1.1(ii)]{YuanSunThreshold} the worst error on each neighborhood has an inverse-power lower bound. That bound precludes~\eqref{holder}, so every level is feasible although~$K$ is a minimal attractor. An explicit solution of~\eqref{path} for that family is given in~\cite[Section~5.2]{YuanSunThreshold}.

\section{Three strict bimatrix games}\label{sec:examples}

In each game the entries of each column of~$U$ are distinct, as are the entries of each row of~$V$. We write~$ij$ for the profile~$(i,j)$ when both actions are numbered.

\subsection{Unit powers without resilience to aggregate deviations}

Strict resilience to aggregate deviations (s-rad) requires~$\Phi(h,p)<0$ for every~$h\in H$ and~$p\in E$~\cite[Definition~5]{ALM}. This implies the unit-weight cavity inequalities. To see why other pairs can be omitted, consider
\begin{equation*}
 U=\begin{pmatrix}0&3&0\\1&0&1\end{pmatrix},\qquad
 V=\begin{pmatrix}1&0&-1/2\\0&1&-1/2\end{pmatrix}.
\end{equation*}
The cycle~$11\to21\to22\to12\to11$ covers the first two columns and has no outgoing edge. Yet~$\Phi(22,13)=3-3/2=3/2$. The row change in this sum contributes nothing to the probability of leaving~$H$, which is simply~$x_{2,3}$. There are no cavities and Theorem~\ref{bimat} gives~$\Lambda(w)=-t_3/2$. In particular~$\Lambda(\one)=-1/2$. For another example of an attracting subgame violating resilience to aggregate deviations, see~\cite[Figure~13]{ALM}.

This game also illustrates the role of the closed simplex in~\eqref{lp}. Under the normalization of Corollary~\ref{opt}, the supremum of~$-\Lambda$ is~$1/2$. No strictly positive vector attains it, since then~$t_3<1$.

\subsection{Contraction requires unequal powers}

Take
\begin{equation*}
 U=\begin{pmatrix}0&1&1\\1&0&0\\1/2&-5&-1\end{pmatrix},\qquad
 V=\begin{pmatrix}1&0&-5\\0&1&3/4\\0&1&-1\end{pmatrix}.
\end{equation*}
The cycle~$11\to21\to22\to12\to11$ and the two paths
\begin{equation*}
 11\to31\to32\to22,\qquad 21\to23\to13\to11
\end{equation*}
make~$H=A\setminus\{33\}$ strongly connected. No edge enters~$33$. Write~$Z_w=x_{1,3}^s x_{2,3}^t$. The four cavity values, in the order~$11,12,21,22$, are
\begin{equation*}
 s/2-6t,\qquad -6s-5t,\qquad -s/2+3t/4,\qquad -5s-t/4\,.
\end{equation*}
The single-player terms are~$-s,-2s,-t,-2t$. Hence unit powers give~$\Lambda=1/4$, whereas~$(s,t)=(2,1)$ gives~$\Lambda=-1/4$.

Normalize just the two powers that occur in~$Z_w$ by~$s+t=1$. The third cavity and the single-player term~$-t$ imply
\begin{equation*}
 -\Lambda\le\min\{s/2-3t/4,t\}\le 2/9\,.
\end{equation*}
The two bounds coincide at~$(s,t)=(7/9,2/9)$, where all remaining forms are at most~$-2/9$. In this example the optimal rate also admits a uniform constant in~\eqref{exponent}. To see this, put~$p=x_{1,3}$, $q=x_{2,3}$ and~$M=p^{7/9}q^{2/9}$. By multiaffinity, $\dot M/M$ is the average under independent play of the eight forms above and the value zero at~$33$. Since~$pq\le M$, for~$0<M<1$ we have
\begin{equation*}
 \frac{\dot M}{M}\le-\frac29(1-pq)\le-\frac29(1-M)\,.
\end{equation*}
Integration gives~$M(t)/(1-M(t))\le e^{-2t/9}M(0)/(1-M(0))$. Hence~$M(t)\le2e^{-2t/9}M(0)$ whenever~$M(0)\le1/2$, including~$M(0)=0$ by invariance.

\subsection{An infeasible level without contracting powers}\label{sec:17}

Index rows by~$a,k$ and columns by~$b,j,\ell$. Take
\begin{equation*}
 U=\begin{pmatrix}0&3&0\\1&1&1\end{pmatrix},\qquad
 V=\begin{pmatrix}0&1&2\\2&3&1\end{pmatrix}.
\end{equation*}
All profiles except~$(a,b)$ form a sink, as witnessed by the improvement cycle
\begin{equation*}
 (k,b)\to(k,j)\to(a,j)\to(a,\ell)\to(k,\ell)\to(k,b)
\end{equation*}
and the absence of an edge entering~$(a,b)$. In particular, the first assertion of~\cite[Lemma~A.8]{BS} requires qualification. This strict two-row game has a sink that is not a product. Although~$j$ strictly dominates~$b$, the sink contains~$(k,b)$, so deleting dominated actions can change the sink. A related example in which the entire graph is strongly connected appears in~\cite[Figure~6]{BP}.

For~$Z_w=x_{1,a}^s x_{2,b}^t$ the cavities based at~$(k,j)$ and~$(k,\ell)$ require
\begin{equation*}
 2s-t<0,\qquad -s+t<0\,.
\end{equation*}
Their gain product in Proposition~\ref{cycle} is two. With~$s+t=1$, the minimum of~$\Lambda$ is~$1/5$, attained where the two forms agree at~$(s,t)=(2/5,3/5)$. We now show how the order in which actions become unavailable forces an infeasible level.

\begin{proposition}\label{robust17}
For~$L=4$, level~$17$ is infeasible even with the tolerance~$\delta=1/64$ of Theorem~\ref{finite}. In particular~\eqref{holder} holds with
\begin{equation*}
 \theta=1/274,\qquad \lambda=1/4352,\qquad r=3^{-35072}
\end{equation*}
throughout the open ball of radius~$1/256$ about these payoffs in the maximum norm.
\end{proposition}
\begin{proof}
All eight crossing rectangles contain~$a$ and~$b$. Suppress player indices and use~$u=h/17$ for grid time. The initial bounds~$q_i^0\ge-\delta$ and~$q_a^0+q_b^0\le1+\delta$ imply that each difference from the corresponding baseline~$q_a^0$ or~$q_b^0$ is at least~$-1-3\delta$. At the start of a step, a selected action has coordinate at most~$8/17+\delta$, so its difference from the baseline is at most~$8/17+2\delta$. Taking a difference of velocities in~\eqref{grid} costs at most~$2\delta$ per unit time.

For actions present in the rectangle we obtain the following successive bounds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=3pt]
 \item Column~$j$ earns one more than~$b$ against either row. Thus
 \begin{equation*}
 q_j(u)-q_b(u)\ge u-1-(3+2u)\delta\,.
 \end{equation*}
 This excludes~$j$ from time~$2$ onward.
 \item Row~$k$ earns at least~$-2$ relative to~$a$, and exactly one more once~$j$ is excluded. For~$u\ge2$,
 \begin{equation*}
 q_k(u)-q_a(u)\ge -1-4+(u-2)-(3+2u)\delta\,.
 \end{equation*}
 This excludes~$k$ from time~$8$ onward.
 \item Column~$\ell$ earns at least~$-1$ relative to~$b$, and exactly two more once~$k$ is excluded. For~$u\ge8$,
 \begin{equation*}
 q_\ell(u)-q_b(u)\ge -1-8+2(u-8)-(3+2u)\delta\,.
 \end{equation*}
 This excludes~$\ell$ from time~$13$ onward.
\end{enumerate}
Each lower bound is increasing and at its stated exclusion time is at least~$1-29\delta>8/17+2\delta$. An absent action is excluded from the start. At time~$13$ another step is required, but the only possible profile is~$(a,b)\notin H$.

We have~$\beta=127/128>16/17$. Taking~$s_0=256$ in~\eqref{errors} works since~$\log 5<\log 6<2$ and~$40e^{-1024/17}<40\cdot 2^{-60}<1/128$. Formula~\eqref{constants} gives the stated bounds. Changing each payoff by less than~$1/256$ changes each pure growth rate by less than~$1/128$ and keeps its magnitude below four. Theorem~\ref{finite} applies.
\end{proof}

The small value of~$r$ in Proposition~\ref{robust17} reflects the uniform error estimates in the proof. The obstruction to fixed powers comes from imposing both cavity inequalities at once. The finite test can discard one column before comparing the two rows.

\section{A three-player separation}\label{sec:three}

The bimatrix proof replaces a joint distribution by the product of its marginals. With three players, one player's deviation payoff can depend on how the other two actions are coupled. The following game shows that this can reverse the sign of the exponent and make every finite level feasible.

Player~1 chooses~$\ActA,\ActB$ or~$\ActO$. Players~2 and~3 choose~$j,k\in\{0,1,2\}$, respectively. The payoffs to player~1 are
\begin{equation*}
 u_1(\ActA,j,k)=0,\quad
 u_1(\ActB,j,k)=3\cdot\one_{\{j\ne k\}},\quad
 u_1(\ActO,j,k)=f_{jk}=\frac{4\cdot\one_{\{(j,k)=(0,1)\}}-1}{3}\,.
\end{equation*}
The other two players have a common payoff. It is zero on the~$\ActB$ layer and equals~$C_{jk}$ on the~$\ActA$ and~$\ActO$ layers, where
\begin{equation*}
 C=\begin{pmatrix}-2&2&0\\0&-2&2\\2&0&-2\end{pmatrix}.
\end{equation*}

\begin{proposition}\label{three}
The game has a unique sink~$H$, consisting of the two full layers~$\ActA,\ActB$ and the profile~$(\ActO,0,1)$. For this sink
\begin{equation*}
 \Lambda(\one)=-1/27,\qquad B(\one)=1/9,\qquad B(w)\ge w_{1,\ActO}/9\quad(w>0)\,.
\end{equation*}
Condition~\eqref{wt:W} holds for unit powers, yet every level of Section~\ref{sec:levels} is feasible.
\end{proposition}

\begin{proof}
All profiles in the~$\ActB$ layer communicate by ties. At any diagonal pair~$(j,j)$ player~1 can switch to~$\ActA$ by a tie, and player~3 can then switch to any~$k$. From every~$\ActA$ profile player~1 can return to~$\ActB$. At~$(0,1)$ player~1 can move from~$\ActA$ to~$\ActO$ and then to~$\ActB$. Neither of the other players can improve even weakly by changing action at~$(\ActO,0,1)$. All remaining~$\ActO$ profiles admit a strict improvement to~$\ActB$ and none can be reached from the claimed sink.

\emph{Reduction to the first layer.}
Consider~$F\subseteq H$ and~$\pi\in\PP_F$. The bounds below apply also to measures in Theorem~\ref{rate} by the construction in Proposition~\ref{poly}. If~$\ActO\in F_1$, then~$F_2\times F_3=\{(0,1)\}$. At this pair the three payoffs to player~1 are distinct, so~\eqref{moments} forces~$F_1$ to be a singleton. A minimal deviation from~$(\ActO,0,1)$ changes only player~2 or~3 and loses at least two.

If~$F_2\times F_3=\{(0,1)\}$ and~$\ActO\notin F_1$, the same singleton argument applies. A minimal deviation changes player~1 to~$\ActO$ and exactly one other player. The sum of gains is at most~$1-2=-1$ on~$\ActA$ and at most~$-2+0=-2$ on~$\ActB$.

In all remaining cases, prescribing~$\ActO$ alone is the unique minimal deviation. If~$\ActB\in F_1$, the mean growth of~$\ActB$ is zero by~\eqref{moments}. Subtracting it from the growth of~$\ActO$ leaves~$f_{jk}-3\cdot\one_{\{j\ne k\}}\le-1/3$ pointwise. It remains to consider~$F_1=\{\ActA\}$.

\emph{Stationary pairs.}
Write~$y,z$ for the mixed actions of players~2 and~3. On the~$\ActA$ layer the common payoff satisfies
\begin{equation*}
 \frac{d}{dt}(y^\T C z)
 =\Var_{j\sim y}\big((Cz)_j\big)
  +\Var_{k\sim z}\big((y^\T C)_k\big)\,.
\end{equation*}
Integrating against an invariant probability gives zero. Both variances therefore vanish almost surely, which means that almost every pair is stationary. For a joint distribution~$\pi\in\PP_F$ with marginals~$y,z$, write~$\pi_{jk}=\pi_{(\ActA,j,k)}$. The equations
\begin{equation}\label{stationary}
 (Cz)_j=(y^\T C)_k=\sum_{a,b}\pi_{ab} C_{ab}\qquad(j\in F_2,\ k\in F_3)
\end{equation}
also make the marginal pair stationary. For the growth of~$\ActO$, a stationary product assigns mass~$y_0z_1$ to~$(0,1)$, whereas the marginal constraints on~$\pi$ give only~$\pi_{01}\le\min(y_0,z_1)$.

Every row and column has distinct entries, so a singleton support on one side forces the other to be a singleton. In~\eqref{stationary} this also forces both~$F_2,F_3$ to be singletons, ruling out a point mass on~$(0,1)$ in the remaining cases. If either support is full, both marginals are uniform, since the row and column sums vanish and~$C$ has rank two.

For two-element supports~$I=\supp y$, $J=\supp z$ with~$y_0z_1>0$, the only possibilities are listed below. In each row, equate the entries of~$Cz$ on~$I$ and of~$y^\T C$ on~$J$.
\begin{equation*}
\begin{array}{cc|ccc}
 I&J& y_0&z_1&y_0 z_1\\ \hline
 \{0,1\}&\{0,1\}&1/3&1/3&1/9\\
 \{0,1\}&\{1,2\}&2/3&1/3&2/9\\
 \{0,2\}&\{0,1\}&1/3&2/3&2/9\\
 \{0,2\}&\{1,2\}&\multicolumn{3}{c}{\text{no solution}}
\end{array}
\end{equation*}
For example, the second row gives~$2z_1=2-4z_1$ and~$4y_0-2=2-2y_0$. In the last row, action~$0$ strictly dominates~$2$ on the indicated columns.

\emph{Two different maxima.}
Every relevant stationary product thus satisfies~$y_0 z_1\le2/9$. The mean growth of~$\ActO$ is at most~$(4\cdot2/9-1)/3=-1/27$. Equality holds at the stationary point with~$y=(2/3,1/3,0)$ and~$z=(0,1/3,2/3)$. Its point mass realizes the maximum in Theorem~\ref{rate}.

For~$\pi\in\PP_F$ the same table gives~$\pi_{01}\le\min(y_0,z_1)\le1/3$. Thus~$B(\one)\le1/9$. On the full~$\ActA$ layer~$F^0$, put mass~$1/3$ on each of
\begin{equation}\label{atoms}
 (\ActA,0,1),\qquad(\ActA,1,0),\qquad(\ActA,2,2)\,.
\end{equation}
The marginals of players~2 and~3 are uniform and the common mean payoff is~$(2+0-2)/3=0$. This distribution belongs to~$\PP_{F^0}$ and gives the deviation to~$\ActO$ mean growth~$1/9$, proving both assertions about~$B$.

Finally take the crossing rectangle~$F'=\{\ActA,\ActO\}\times\{0,1,2\}^2$. Set
\begin{equation*}
 q_{1,\ActO}(s)=1+s/9,\qquad q_{ia}(s)=0\quad\text{for all other }(i,a)\in J_{F'}\,.
\end{equation*}
Its active rectangle is~$F^0$. The equal mixture in~\eqref{atoms} gives precisely this velocity on~$J_{F'}$. Every outside profile in~$F'$ uses~$\ActO$, so~$D_{F'}(q(s))=1+s/9$. This proves~\eqref{path}, and Lemma~\ref{layers} gives feasibility at every level.
\end{proof}

The example uses ties. It shows that the middle implication of Corollary~\ref{chain} fails for general three-player games. The distribution in~\eqref{atoms} is itself invariant, since each of its atoms is a stationary vertex. This mixture is nonergodic and gives no mass to the relative interior of the active face required in Theorem~\ref{rate}. At~$(\ActA,0,1)$, switching to~$\ActO$ alone leaves the profile in~$H$. On the relative interior of the active face, the only stationary pair consists of two uniform marginals. Every invariant probability giving full mass to this relative interior therefore gives~$\ActO$ mean growth~$(4/9-1)/3=-5/27$, compared with~$1/9$ in~\eqref{atoms}.

\paragraph{Exact calculations.}
The accompanying Python 3 script \texttt{anc/exact\_checks.py} uses only the standard library. It checks the sinks in Sections~\ref{sec:examples} and~\ref{sec:three}, the bimatrix exponents and the two optima under~$s+t=1$ by rational arithmetic. It propagates the exclusion bounds for all eight crossing rectangles at level~$17$ and checks the constants in Proposition~\ref{robust17}. For Proposition~\ref{three} it tests all nine pairs of two-element supports and verifies the velocity given by~\eqref{atoms}.


\begin{thebibliography}{LFF$^{+}$20}
\raggedright

\bibitem[ALM26]{ALM}
O.~Abbadi, R.~Laraki, and P.~Mertikopoulos.
\href{https://proceedings.mlr.press/v306/abbadi26a.html}{What preferences can---and cannot---predict in multi-agent online learning}.
In \emph{Proceedings of the 43rd International Conference on Machine Learning}, PMLR \textbf{306} (2026), 22--68.

\bibitem[BP26]{BP}
O.~Biggar and C.~H.~Papadimitriou.
\href{https://proceedings.mlr.press/v313/biggar26a.html}{Sink equilibria and the attractors of learning in games}.
In \emph{Proceedings of the 37th International Conference on Algorithmic Learning Theory}, PMLR \textbf{313} (2026), 1--21.

\bibitem[BS23]{BS}
O.~Biggar and I.~Shames.
\href{https://proceedings.mlr.press/v201/biggar23a.html}{The replicator dynamic, chain components and the response graph}.
In \emph{Proceedings of the 34th International Conference on Algorithmic Learning Theory}, PMLR \textbf{201} (2023), 237--258.

\bibitem[HS22]{HS}
J.~Hofbauer and S.~J.~Schreiber.
Permanence via invasion graphs: incorporating community assembly into modern coexistence theory.
\emph{Journal of Mathematical Biology} \textbf{85} (2022), article 54.
\href{https://doi.org/10.1007/s00285-022-01815-2}{doi:10.1007/s00285-022-01815-2}.

\bibitem[LFF$^{+}$20]{Lakshmi}
M.~V.~Lakshmi, G.~Fantuzzi, J.~D.~Fern\'andez-Caballero, Y.~Hwang, and S.~I.~Chernyshenko.
Finding extremal periodic orbits with polynomial optimization, with application to a nine-mode model of shear flow.
\emph{SIAM Journal on Applied Dynamical Systems} \textbf{19} (2020), 763--787.
\href{https://doi.org/10.1137/19M1267647}{doi:10.1137/19M1267647}.

\bibitem[NDP20]{ADP}
H.~Najafi Alishah, P.~Duarte, and T.~Peixe.
Asymptotic Poincar\'e maps along the edges of polytopes.
\emph{Nonlinearity} \textbf{33} (2020), 469--510.
\href{https://doi.org/10.1088/1361-6544/ab49e6}{doi:10.1088/1361-6544/ab49e6}.

\bibitem[TGD18]{TGD}
I.~Tobasco, D.~Goluskin, and C.~R.~Doering.
Optimal bounds and extremal trajectories for time averages in nonlinear dynamical systems.
\emph{Physics Letters A} \textbf{382} (2018), 382--386.
\href{https://doi.org/10.1016/j.physleta.2017.12.023}{doi:10.1016/j.physleta.2017.12.023}.

\bibitem[YS26]{YuanSunThreshold}
R.~Yuan and Z.~Sun.
A heteroclinic threshold for the replicator dynamics in four-by-four games.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25424814}{doi:10.5281/zenodo.25424814}.

\end{thebibliography}
\end{document}